\documentclass[11pt]{article}

\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[margin=1in]{geometry}
\usepackage[hidelinks]{hyperref}

\hypersetup{
  pdftitle={The Sharp Exponential Constant for 6-Regular Circulant Matrices},
  pdfauthor={Yair Lavi}
}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{corollary}[theorem]{Corollary}
\DeclareMathSizes{9}{10}{8}{8}
\DeclareMathSizes{10}{10}{8}{8}
\DeclareMathSizes{10.95}{10}{8}{8}
\DeclareMathSizes{12}{10}{8}{8}
\providecommand{\tightlist}{\setlength{\itemsep}{0pt}\setlength{\parskip}{0pt}}

\title{The Sharp Exponential Constant for 6-Regular Circulant Matrices}
\author{Yair Lavi}
\date{24 September 2026}

\begin{document}
\maketitle

\begin{abstract}
We prove that, for every integer \(n\ge6\) and six-element set
\(S\subseteq\mathbb Z_n\), the binary circulant
\(C_n(S)=(\mathrm{1}_{\{j-i\in S\}})_{i,j\in\mathbb Z_n}\) satisfies

\[
\operatorname{per}C_n(S)\ge
\left(\frac{3125}{1296}e^{7/250000}\right)^n.
\]

For every integer \(d\ge2\), we also identify the optimal uniform base as the
limit of an explicit sequence of circulants:

\[
\inf_{n\ge d}\ \inf_{\substack{S\subseteq\mathbb Z_n\\|S|=d}}
\operatorname{per}C_n(S)^{1/n}
=\lim_{q\to\infty}
\operatorname{per}C_{q^{d-1}}(\{0,1,q,\ldots,q^{d-2}\})^{1/q^{d-1}},
\]

where \(q\) runs through integers at least \(2\). In degree six this base is at
most \(163812873663198^{1/35}\). The lower bound strictly improves the sharp
uniform base \(3125/1296\) for unrestricted binary \(6\)-regular matrices.
This resolves the surviving circulant lower-bound question in Minc's Problem
10; its proposed full upper bound fails even for circulants.
\end{abstract}



\section{Introduction}\label{introduction}

Let \(\Lambda_n^d\) denote the set of \(n\times n\) binary matrices having every
row sum and every column sum equal to \(d\). Two classical exponential bounds
are

\[
\left(\frac{(d-1)^{d-1}}{d^{d-2}}\right)^n
\le \operatorname{per}A
\le (d!)^{n/d},\qquad A\in\Lambda_n^d.
\]

Schrijver and Valiant conjectured the lower inequality and established its
asymptotic optimality \cite{r4}; Schrijver proved it \cite{r5}. Br\`egman proved the upper
inequality \cite{r13} (see also Schrijver's short proof \cite{r3}). Both bases are
asymptotically best possible in the unrestricted class. At degree six they
are

\[
\frac{5^5}{6^4}=\frac{3125}{1296}
\quad\text{and}\quad
(6!)^{1/6}=2.9937951\ldots .
\]

Minc's earlier work studied permanents of circulants \cite{r1,r2}. His 1983 survey
\cite{r14} restates Problem 10 from his 1978 monograph \cite{r15}, explicitly giving both
the unrestricted and circulant scopes. After the correction recorded by
Cheon and Wanless, the problem asks
for

\[
2.31^n<m^n\le\operatorname{per}A\le M^n<2.99^n
\]

for every \(A\in\Lambda_n^6\) and all sufficiently large \(n\), or alternatively
for every circulant in that class and all sufficiently large \(n\)
\cite[Problem~10, p.~246]{r14}; \cite[Problem~10, p.~336]{r6}. The 1983 display actually
prints \(2.29\) at the final endpoint; Cheon and Wanless explicitly identify
this as a typographical error for \(2.99\) \cite[p.~336]{r6}.

The \(2.31\) threshold belongs to Minc's 1978 formulation \cite{r15}. It predates
Schrijver and Valiant's 1980 conjecture of the stronger \(3125/1296\) lower
base \cite{r4} and Schrijver's 1998 proof of that bound \cite{r5}. Minc asked for some
\(m>2.31\); he did not assert that \(2.31\) was the optimal base.

For \(S\subseteq\mathbb Z_n\), put \(C_n(S)=\sum_{s\in S}P^s\), where
\(P_{ij}=1\) exactly when \(j-i=1\) in \(\mathbb Z_n\). Equivalently,
\(C_n(S)_{ij}=1\) exactly when \(j-i\in S\).

The full corrected chain is impossible even for circulants. For \(n=6k\),
the support \(S=\{0,k,2k,3k,4k,5k\}\) gives \(k\) all-one \(6\times6\) blocks
after row and column permutations, so
\(\operatorname{per}C_n(S)=720^k\) and its root rate
\(\operatorname{per}C_n(S)^{1/n}\) is
\(720^{1/6}=2.9937951\ldots>2.99\), with the last inequality equivalent to
\(720\cdot100^6>299^6\).
Cheon and Wanless therefore isolate the sole surviving component: can the
sharp unrestricted lower base be improved for \(6\)-regular circulants? We
answer that question and identify the optimal base. Put

\[
m_{\mathrm{circ},d}
=\inf_{n\ge d}\ \inf_{\substack{S\subseteq\mathbb Z_n\\|S|=d}}
\operatorname{per}C_n(S)^{1/n}.
\]

This infimum is also the optimal asymptotic base if a fixed positive
multiplicative prefactor is allowed: every finite circulant can be repeated as
a disjoint circulant lift, so such a prefactor disappears after taking roots.

Let \(e_1,\ldots,e_{d-1}\) be the standard basis of \(\mathbb Z^{d-1}\) and put
\(D_d=\{0,e_1,\ldots,e_{d-1}\}\). The bipartite graph \(\Gamma_d\) has left
vertices \(L_x\), right vertices \(R_x\) for \(x\in\mathbb Z^{d-1}\), and edges
\(L_xR_{x+s}\) for \(s\in D_d\). To specify the entropy in our answer, let
\(m_k(G)\) count the \(k\)-edge matchings of a finite balanced bipartite graph
\(G\) with \(m\) vertices in each color class. Its matching polynomial is
\(\sum_{k=0}^m(-1)^km_k(G)z^{2m-2k}\), and its normalized matching-root measure
\(\rho_G\) gives mass \(1/(2m)\) to each root, with multiplicity. Let
\(\rho_{\Gamma_d}\) be the weak limit of these measures for the bipartite
graphs of \(C_{q^{d-1}}(\{0,1,q,\ldots,q^{d-2}\})\) as integer \(q\to\infty\).
We define the perfect-matching entropy per vertex by

\[
\lambda_{\Gamma_d}(1)
=\int\log|x|\,d\rho_{\Gamma_d}(x).
\]

Sections 2--4 establish that this limit exists and that the integral is finite.

Our main result is the following.

\begin{theorem}[Sharp circulant constant]\label{thm:sharp}
For every integer \(d\ge2\),

\[
\boxed{
m_{\mathrm{circ},d}=h_d
:=\exp\bigl(2\lambda_{\Gamma_d}(1)\bigr),
}
\]

with \(\Gamma_d\) and \(\lambda_{\Gamma_d}(1)\) as defined above. Moreover, for
integers \(q\ge2\), the bipartite graphs of the connected cyclic quotients
(the circulants below, whose bipartite graphs are connected because \(1\) is
in their support)

\[
C_{q^{d-1}}\bigl(\{0,1,q,\ldots,q^{d-2}\}\bigr)
\]

have, for every fixed radius, the same rooted neighborhoods as \(\Gamma_d\)
when \(q\) is sufficiently large, and their permanent root rates converge to
\(h_d\).
\end{theorem}

Every finite circulant quotient has root rate at least this limit. The proof combines the
coefficientwise matching inequality for bipartite \(2\)-lifts \cite{r9} with local
continuity and endpoint convergence of matching entropy \cite{r7,r8}.

For degree six we obtain the strict factor \(e^{7/250000}\) over the
unrestricted lower base.

\begin{theorem}[Certified degree-six bracket]\label{thm:bracket}
For every \(n\ge6\) and every
six-element \(S\subseteq\mathbb Z_n\),

\[
\operatorname{per}C_n(S)
\ge
\left[\frac{3125}{1296}
\exp\left(\frac7{250000}\right)\right]^n.
\]

Consequently

\[
\boxed{
\frac{3125}{1296}e^{7/250000}
\le m_{\mathrm{circ},6}=h_6
\le 163812873663198^{1/35}.
}
\]
\end{theorem}

The numerical certificate uses only exact integers and rational intervals;
decimal numbers in this paper are for presentation. The upper endpoint is
the exact permanent of the \(35\)-circulant with support
\(\{0,1,3,7,16,24\}\).

We further prove a finite-degree convergence modulus, give a convergent
two-sided moment scheme for evaluating \(h_6\), and report an exact finite
census through order \(31\). These results separate what is now settled from
what remains: the optimal exponent is proved, while a closed form, many-digit
evaluation, strict nonattainment by finite quotients, and a stability theorem
for near minimizers are still open.

\section{Matching entropy and the quotient model}\label{matching-entropy-and-the-quotient-model}

\subsection{Bipartite graphs and matching measures}\label{bipartite-graphs-and-matching-measures}

The matrix \(C_n(S)\) is the bipartite adjacency matrix of the graph with left
and right color classes both indexed by \(\mathbb Z_n\), with

\[
L_x\sim R_y\quad\Longleftrightarrow\quad y-x\in S.
\]

Thus its permanent is the number of perfect matchings of this graph.

For a finite balanced bipartite graph \(G\) with \(m\ge1\) vertices in each color
class and a perfect matching, let \(m_k(G)\) be the number of \(k\)-edge
matchings and put

\[
M(G,t)=\sum_{k=0}^m m_k(G)t^k,
\qquad
P_G(t)=\frac1{2m}\log M(G,t).
\]

Give a matching \(M\) probability \(t^{|M|}/M(G,t)\). Its expected size divided
by \(m\) is

\[
p_G(t)=\frac{tM'(G,t)}{mM(G,t)}.
\]

Because \(G\) has a perfect matching, \(p_G(t)\) increases continuously from \(0\)
to \(1\) as \(t\) runs from \(0\) to infinity. For \(0<p<1\), the matching entropy
is

\[
\lambda_G(p)=P_G(t)-\frac p2\log t,
\qquad p=p_G(t).
\]

Equivalently, \(\lambda_G(p)=\inf_{t>0}[P_G(t)-(p/2)\log t]\):
as a function of \(\log t\), \(P_G(t)\) is convex and its derivative is
\(p_G(t)/2\).

Set \(\lambda_G(0)=0\) by continuity.

At the perfect-matching endpoint,

\[
\lambda_G(1)=\frac1{2m}\log\operatorname{pm}(G),
\]

where \(\operatorname{pm}(G)=m_m(G)\) is the number of perfect matchings. The
matching polynomial and its normalized root measure, recalled from the
introduction, are explicitly

\[
\mu_G(z)=\sum_{k=0}^m(-1)^km_k(G)z^{2m-2k},
\qquad
\rho_G=\frac1{2m}\sum_{\mu_G(\xi)=0}\delta_\xi,
\]

with roots counted according to multiplicity. The measure's support is
contained in
\([-2\sqrt{d-1},2\sqrt{d-1}]\) when \(G\) has maximum degree \(d\ge2\) \cite{r10}. The basic
integral identities are

\[
P_G(t)=\frac12\int\log(1+tx^2)\,d\rho_G(x),
\qquad
\lambda_G(1)=\int\log|x|\,d\rho_G(x).
\]

The self-avoiding-walk tree of a graph rooted at \(v\) has one vertex for each
simple path starting at \(v\), with two paths adjacent when one extends the
other by one edge. For a transitive infinite graph \(L\), local convergence of
finite transitive graphs means that, for every fixed radius, their rooted
neighborhoods eventually agree with a rooted neighborhood of \(L\). The
matching measure \(\rho_L\) is the weak limit of their matching-root measures.
Define

\[
P_L(t)=\frac12\int\log(1+tx^2)\,d\rho_L(x),\qquad
p_L(t)=2tP_L'(t)=\int\frac{tx^2}{1+tx^2}\,d\rho_L(x),
\]

\(\lambda_L(p)=\inf_{t>0}[P_L(t)-(p/2)\log t]\) for \(0<p<1\), and
\(\lambda_L(1)=\lim_{p\uparrow1}\lambda_L(p)\). The function
\(\tau\mapsto P_L(e^\tau)\) is convex with derivative \(p_L(e^\tau)/2\);
therefore the infimum defining \(\lambda_L(p_L(t))\) is attained at \(t\).

\textbf{Local-limit facts used below \cite{r7,r8}.} If bounded-degree finite graphs
\(G_j\) with perfect matchings converge locally to \(L\), their matching
measures converge weakly \cite[Theorem 2.7]{r7}, each moment is the average number
of closed walks from a uniform root in its self-avoiding-walk tree
\cite[Theorem 2.2]{r7}, and both
\(P_{G_j}(t)\to P_L(t)\) for \(t>0\) and
\(\lambda_{G_j}(p)\to\lambda_L(p)\) for \(0\le p<1\)
\cite[Theorem 3.3]{r7}. This limit definition of \(\lambda_L(p)\) agrees with the
infimum above by the integral formulas \cite[Remark 2.7]{r8}. If the \(G_j\) are
also vertex-transitive, \(d\)-regular and bipartite, then
\(\lambda_{G_j}(1)\to\lambda_L(1)\) \cite[Theorem 1.8]{r8}.

For \(L=\Gamma_d\), Section 4 proves
\(\rho_L([-s,s])\le C_ds\). Thus \(\rho_L(\{0\})=0\) and
\(p_L(t)\uparrow1\). Splitting the integral for \(1-p_L(t)\) at
\(|x|=t^{-1/3}\) shows it is \(O(t^{-1/3})\). Since

\[
P_L(t)-\tfrac12\log t
=\tfrac12\int\log(x^2+1/t)\,d\rho_L(x),
\]

the root-mass bound permits passage to the limit \(t\to\infty\) in this
integral. The term \((1-p_L(t))\log t\) vanishes, so the Legendre formula gives
\(\lambda_L(1)=\int\log|x|\,d\rho_L(x)\), as used in the introduction.

\subsection{Every circulant is a lattice quotient}\label{every-circulant-is-a-lattice-quotient}

Translate a \(d\)-element support so that it is

\[
S=\{0,s_1,\ldots,s_{d-1}\}\subseteq\mathbb Z_n.
\]

Let \(H\le\mathbb Z_n\) be the subgroup generated by the \(s_i\), and define

\[
\psi:\mathbb Z^{d-1}\longrightarrow H,
\qquad e_i\longmapsto s_i.
\]

Its kernel \(\Lambda\) is a full-rank lattice. Write
\(A_\Lambda=\mathbb Z^{d-1}/\Lambda\) and let \(G_\Lambda\) have left vertices
\(L_x\), right vertices \(R_x\) for \(x\in A_\Lambda\), and edges \(L_xR_{x+s}\) for
\(s\in D_d\). Each connected component of the circulant bipartite graph is
isomorphic to this quotient graph, whose edges retain their labels in \(D_d\).

All components are isomorphic. If \(|H|=m\), there are \(n/m\) components and

\[
\operatorname{per}C_n(S)^{1/n}
=\operatorname{pm}(G_\Lambda)^{1/m}
=\exp\bigl(2\lambda_{G_\Lambda}(1)\bigr).
\]

The graph \(G_0=\Gamma_d\) is a common cover of all these labelled quotients.

\section{Proof of the sharp constant}\label{proof-of-the-sharp-constant}

\subsection{Unwrapping finite quotients by 2-lifts}\label{unwrapping-finite-quotients-by-2-lifts}

A \(2\)-lift of a graph \(G\) is a graph equipped with a projection to \(G\) such
that every vertex has two preimages and the edges above each edge of \(G\)
form a perfect matching between its two vertex fibers. We use the following
theorem of Csikv\'ari \cite{r9}.

\textbf{Bipartite \(2\)-lift inequality.} If \(\widetilde G\) is a bipartite
\(2\)-lift of a finite bipartite graph \(G\), then for every \(k\),

\[
m_k(\widetilde G)\le m_k(G\sqcup G).
\]

The coefficientwise inequality gives \(M(\widetilde G,t)\le M(G,t)^2\)
for every \(t>0\). Taking pressure per vertex and then the infimum formula
from Section 2.1 gives, with entropy normalized per vertex,

\[
\lambda_{\widetilde G}(p)\le\lambda_G(p),
\qquad 0\le p\le1.
\]

The endpoints follow by continuity of the finite-graph entropies.

For a full-rank lattice \(\Lambda\le\mathbb Z^{d-1}\), the quotient
\(\Lambda/2\Lambda\) is isomorphic to \((\mathbb Z/2\mathbb Z)^{d-1}\). Choose a
composition series between \(\Lambda\) and \(2\Lambda\). For an index-two
inclusion \(\Lambda'\subset\Lambda\), every vertex fiber of
\(G_{\Lambda'}\to G_\Lambda\) has two elements, and each edge label
\(s\in D_d\) maps that fiber bijectively to the fiber of its neighboring
vertex. Thus each successive labelled quotient is a bipartite \(2\)-lift.
The labels remain distinct in every refinement because they are distinct
modulo \(\Lambda\). Hence

\[
\lambda_{G_\Lambda}(p)
\ge\lambda_{G_{2\Lambda}}(p)
\ge\lambda_{G_{4\Lambda}}(p)
\ge\cdots .
\]

Every nonzero lattice vector in \(2^j\Lambda\) has length tending to infinity with
\(j\). Therefore

\[
G_{2^j\Lambda}\longrightarrow\Gamma_d
\]

locally. Finite-activity continuity of matching entropy gives

\[
\lambda_{G_\Lambda}(p)\ge\lambda_{\Gamma_d}(p),
\qquad 0\le p<1.
\]

The quotient \(G_\Lambda\) has a perfect matching, for example the matching
formed by all edges carrying the label \(0\). Thus its finite endpoint is
well-defined and \(\lambda_{G_\Lambda}(p)\to\lambda_{G_\Lambda}(1)\) as
\(p\uparrow1\). Letting \(p\uparrow1\) therefore yields

\[
\lambda_{G_\Lambda}(1)\ge\lambda_{\Gamma_d}(1).
\]

By the component calculation in Section 2.2,

\[
\operatorname{per}C_n(S)^{1/n}\ge h_d.
\]

This proves \(m_{\mathrm{circ},d}\ge h_d\).

\subsection{Explicit cyclic quotients attain the limit}\label{explicit-cyclic-quotients-attain-the-limit}

For an integer \(q\ge2\), put

\[
n_q=q^{d-1},
\qquad
S_q=\{0,1,q,q^2,\ldots,q^{d-2}\}
\subseteq\mathbb Z_{q^{d-1}}.
\]

Let \(G_q\) be the bipartite graph of \(C_{n_q}(S_q)\). The support generates
\(\mathbb Z_{n_q}\) because it contains \(1\). The lattice describing this
quotient is the kernel of

\[
\phi_q:\mathbb Z^{d-1}\longrightarrow\mathbb Z_{q^{d-1}},
\qquad
(a_0,\ldots,a_{d-2})\longmapsto
\sum_{j=0}^{d-2}a_jq^j.
\]

Fix \(R\). If \(q>R\), \(\sum_j|a_j|\le R\), and \(\phi_q(a)=0\), then

\[
\left|\sum_j a_jq^j\right|
\le Rq^{d-2}<q^{d-1}.
\]

The congruence is therefore an equality in the integers. Reduction modulo
\(q\) gives \(a_0=0\); division by \(q\) and induction give \(a=0\). Hence the
shortest nonzero vector of \(\ker\phi_q\) tends to infinity, and

\[
G_q\longrightarrow\Gamma_d
\]

locally.

These finite graphs are vertex-transitive: translations act transitively on
each color class, and
\(L_x\mapsto R_{-x}\), \(R_y\mapsto L_{-y}\) exchanges the classes. Endpoint
convergence for vertex-transitive bipartite graphs \cite{r8} now gives

\[
\lim_{q\to\infty}
\operatorname{per}C_{q^{d-1}}(S_q)^{1/q^{d-1}}
=\exp\bigl(2\lambda_{\Gamma_d}(1)\bigr)=h_d.
\]

Thus \(m_{\mathrm{circ},d}\le h_d\), completing the proof of Theorem 1.1.

\section{A quantitative quotient-convergence theorem}\label{a-quantitative-quotient-convergence-theorem}

The preceding proof is qualitative. A shortest-lattice-vector parameter gives an
explicit rate. Throughout this section, \(\Lambda\le\mathbb Z^{d-1}\) is
full-rank and the images of \(0,e_1,\ldots,e_{d-1}\) in
\(\mathbb Z^{d-1}/\Lambda\) are distinct.

These assumptions make \(G_\Lambda\) a finite \(d\)-regular bipartite graph, and
it is vertex-transitive. Translations act transitively within each color
class, while
\(L_x\mapsto R_{-x}\) and \(R_y\mapsto L_{-y}\) exchange the two classes and
preserve adjacency.

For \(a=(a_1,\ldots,a_{d-1})\in\mathbb Z^{d-1}\), define

\[
p(a)=\sum_i\max(a_i,0),
\qquad
n(a)=\sum_i\max(-a_i,0),
\]

\[
\|a\|_D=2\max\{p(a),n(a)\},
\qquad
\sigma(\Lambda)=\min_{0\ne a\in\Lambda}\|a\|_D.
\]

The norm has a direct graph meaning:

\[
\operatorname{dist}_{\Gamma_d}(L_0,L_a)=\|a\|_D.
\]

Indeed, a path of length \(2k\) expresses \(a\) as a sum of \(k\) elements of
\(D_d\) minus another such sum, giving the lower bound;
listing the positive and negative coordinate units and padding the shorter
list with zeros gives equality.

Put

\[
B_d=2\sqrt{d-1},
\qquad
C_d=\frac{2\sqrt{d-1}}d.
\]

For a finite transitive \(d\)-regular bipartite graph on \(2m\) vertices, write
its squared positive matching roots as
\(0<\gamma_1\le\cdots\le\gamma_m\). Csikv\'ari's ordered-root estimate \cite{r8}
states that

\[
\gamma_k\ge\frac{d^2k^2}{4(d-1)m^2}.
\]

The matching-polynomial roots are \(\pm\sqrt{\gamma_k}\), each with mass
\(1/(2m)\). Therefore, if \(j\) of the \(\gamma_k\) are at most \(s^2\), then
\(j/m\le 2\sqrt{d-1}s/d\), and so

\[
\rho_G([-s,s])\le C_ds\qquad(s\ge0).
\]

The same estimate passes to every bounded-degree local limit of such graphs.
Indeed, if \(G_j\to L\) locally, then their matching measures converge weakly.
For any \(\eta>0\), the portmanteau theorem applied to
\((-s-\eta,s+\eta)\) gives

\[
\rho_L([-s,s])
\le \rho_L((-s-\eta,s+\eta))
\le \liminf_{j\to\infty}\rho_{G_j}((-s-\eta,s+\eta))
\le C_d(s+\eta);
\]

letting \(\eta\downarrow0\) gives the asserted bound for \(\rho_L\).

\begin{theorem}[Finite-degree modulus]\label{thm:modulus}
Let \(d\ge2\) and \(N\ge1\) be
integers with \(2N<\sigma(\Lambda)\). For \(\varepsilon>0\), set

\[
u=\frac\varepsilon{B_d},
\qquad
r=(\sqrt{1+u^2}-u)^2.
\]

Then

\[
\boxed{
0\le\lambda_{G_\Lambda}(1)-\lambda_{\Gamma_d}(1)
\le
\frac{2r^{N+1}}{(N+1)(1-r)}
+\frac{\pi C_d}{2}\varepsilon .
}
\]
\end{theorem}

\begin{proof}
The covering map \(\Gamma_d\to G_\Lambda\) is injective on every
rooted ball of radius \(N\), since two lifts of one ball vertex would be at
distance at most \(2N<\sigma(\Lambda)\). It also preserves every edge between
ball vertices: an edge from the chosen lift of one endpoint reaches a lift
of the other at distance at most \(2N+1\) from its chosen lift. Because
\(\sigma(\Lambda)\) is even, \(2N<\sigma(\Lambda)\) implies
\(2N+1<\sigma(\Lambda)\), so these lifts coincide. Thus the rooted \(N\)-balls
are isomorphic. The \(k\)th matching-measure moment counts length-\(k\) closed
walks in the self-avoiding-walk tree, which remain inside radius
\(\lfloor k/2\rfloor\). Hence the matching measures of
\(G_\Lambda\) and \(\Gamma_d\) have equal moments through degree \(2N\).

Regularize the endpoint logarithm by

\[
\phi_\varepsilon(x)=\frac12\log(x^2+\varepsilon^2).
\]

If \(F(s)=\rho([-s,s])\le C_ds\), a layer-cake calculation gives

\[
0\le\int(\phi_\varepsilon(x)-\log|x|)\,d\rho(x)
\le\frac{\pi C_d}{2}\varepsilon.
\]

On \([-B_d,B_d]\), the Chebyshev expansion has the form

\[
\phi_\varepsilon(x)=A_0+
\sum_{k\ge1}\frac{(-1)^{k+1}r^k}{k}
T_{2k}(x/B_d).
\]

Truncation after \(k=N\) has uniform error at most
\(r^{N+1}/((N+1)(1-r))\).

The two measures integrate the truncated polynomial equally, so their
regularized logarithmic integrals differ by at most twice this error. The two
regularization losses lie in the same interval; comparing them costs one copy
of its length. The lower inequality is the finite-abelian-quotient argument
of Section 3.1. Combining the estimates proves the claim.
\end{proof}

Choosing parameters explicitly gives a closed form.

\begin{corollary}\label{cor:modulus}
Put \(M=N+1\ge2\) and suppose \(2(M-1)<\sigma(\Lambda)\).
Then

\[
\boxed{
0\le\lambda_{G_\Lambda}(1)-\lambda_{\Gamma_d}(1)
\le
\frac{\pi(d-1)}d\frac{\log M}{M}
+\frac{4e^{1/100}}{M\log M}.
}
\]
\end{corollary}

To obtain this, take \(\varepsilon=B_d\log M/(2M)\), so
\(u=\log M/(2M)\) and \(r=e^{-2\operatorname{arsinh}u}\). The inequalities
\(\operatorname{arsinh}u\ge u-u^3/6\) and

\[
\frac{(\log M)^3}{24M^2}\le\frac1{100}
\]

for \(M\ge2\) give \(r^M\le e^{1/100}/M\). Also
\(u\le1/(2e)<1/5\), whence

\[
1-r=2u(\sqrt{1+u^2}-u)\ge u.
\]

Thus the Chebyshev term in Theorem 4.1 is at most
\(4e^{1/100}/(M\log M)\); its smoothing term is
\(\pi(d-1)\log M/(dM)\), as displayed.

For the radix lattice, one has exactly

\[
\sigma(\ker\phi_q)=2q.
\]

If \(\max\{p(a),n(a)\}<q\), the positive and negative weighted base-\(q\) sums
are separately smaller than \(q^{d-1}\). Their congruence therefore makes them
equal as integers, and reduction modulo \(q\) followed by induction forces
\(a=0\). Conversely, \(q(0,\ldots,0,1)\) lies in \(\ker\phi_q\) and has
\(D_d\)-norm \(2q\).
This proves the displayed equality. Taking \(N=q-1\) yields

\[
0\le\lambda_{G_q}(1)-\lambda_{\Gamma_d}(1)
\le
\frac{\pi(d-1)}d\frac{\log q}{q}
+\frac{4e^{1/100}}{q\log q}.
\]

For \(d=6\), if

\[
H_q=
\operatorname{per}C_{q^5}(\{0,1,q,q^2,q^3,q^4\})^{1/q^5},
\]

then

\[
1\le\frac{H_q}{h_6}
\le\exp\left(
\frac{5\pi}{3}\frac{\log q}{q}
+\frac{8e^{1/100}}{q\log q}
\right).
\]

\section{Explicit lower bounds in degree six}\label{explicit-lower-bounds-in-degree-six}

\subsection{A symbolic strict improvement}\label{a-symbolic-strict-improvement}

The generic lattice description already implies strict improvement over the
Schrijver base. In fact, any three distinct support elements \(s,t,u\) in a
binary circulant give the simple \(6\)-cycle

\[
L_0\to R_s\to L_{s-t}\to R_{s-t+u}\to L_{u-t}\to R_u\to L_0.
\]

The three left vertices and three right vertices are pairwise distinct
within their respective color classes because \(s,t,u\) are distinct.

For \(0\le p\le1\), define

\[
\mathbb G_d(p)=\frac12\left[
p\log\frac dp+(d-p)\log\left(1-\frac pd\right)
-2(1-p)\log(1-p)
\right],
\]

with the endpoint values understood continuously. Csikv\'ari's short-cycle
gap theorem \cite{r8} says that, for a transitive \(d\)-regular bipartite graph
containing an \(\ell\)-cycle,

\[
\lambda_G(1)-\mathbb G_d(1)
\ge
\int_0^1
\left(\frac1{4d}\min\{x,(1-x)^2\}\right)^\ell dx,
\]

where

\[
\mathbb G_d(1)
=\frac12\log\frac{(d-1)^{d-1}}{d^{d-2}}.
\]

For \(d=6\) and \(\ell=6\), put

\[
I_6=
\int_0^1
\left(\frac1{24}\min\{x,(1-x)^2\}\right)^6dx.
\]

Writing \(\varphi=(1+\sqrt5)/2\), one obtains

\[
I_6=\frac1{24^6}
\left(\frac{\varphi^{-14}}7+\frac{\varphi^{-13}}{13}\right)
=\frac{457}{2173796352}
-\frac{545\sqrt5}{5796790272}>0.
\]

Thus, without computation,

\[
\operatorname{per}C_n(S)
\ge\left(\frac{3125}{1296}e^{2I_6}\right)^n.
\]

Call \(S\) \emph{Sidon modulo \(n\)} if the ordered differences \(a-b\) for distinct
\(a,b\in S\) are pairwise distinct modulo \(n\). If \(S\) is not Sidon, a
repeated ordered difference gives a \(4\)-cycle and the same argument replaces
\(I_6\) by

\[
I_4=
\frac{727}{29859840}-\frac{65\sqrt5}{5971968}
=9.307059668\ldots\times10^{-9}.
\]

Every six-set is non-Sidon for \(n\le30\), since its \(30\) nonzero ordered
differences cannot all be distinct in \(\mathbb Z_n\).

\subsection{Exact moments of the generic lattice}\label{exact-moments-of-the-generic-lattice}

The stronger bound in Theorem 1.2 comes from the matching measure
\(\rho_{\Gamma_6}\). Its moment \(\mu_k=\int x^k\,d\rho_{\Gamma_6}(x)\) is the
number of length-\(k\) closed walks from the root of the self-avoiding-walk tree
of \(\Gamma_6\) \cite{r7}. Odd moments vanish. Exact enumeration gives:

\begin{center}
\small
\setlength{\tabcolsep}{5pt}
\begin{tabular}{r r @{\hspace{1.2em}} r r}
\hline
$2j$ & $\mu_{2j}$ & $2j$ & $\mu_{2j}$ \\
\hline
0 & 1 & 18 & 15356334036 \\
2 & 6 & 20 & 268021382436 \\
4 & 66 & 22 & 4731256843176 \\
6 & 876 & 24 & 84316269917196 \\
8 & 12786 & 26 & 1514802320358216 \\
10 & 197796 & 28 & 27404472908976936 \\
12 & 3183036 & 30 & 498786397086170496 \\
14 & 52710216 & 32 & 9126710952996738306 \\
16 & 892040706 &  &  \\
\hline
\end{tabular}
\end{center}

For completeness, the recursion is as follows. In the symmetric model put
\(A=\mathbb Z^d/\mathbb Z(1,\ldots,1)\) and join \(L_a\) to \(R_{a+e_i}\) for
\(0\le i<d\). Coordinate sum modulo \(d\) is well-defined on \(A\), and the
differences \(e_i-e_j\) generate its sum-zero kernel. Hence the symmetric
graph has exactly \(d\) components. The \textbf{component} with left coordinate
sum \(0\) and right coordinate sum \(1\) modulo \(d\) is \(\Gamma_d\): each class in
that component has a unique representative in \(\mathbb Z^d\) of coordinate
sum \(0\) or \(1\),
respectively, and dropping the last coordinate gives exactly the edge
displacements \(D_d\). In one fixed color class, two such representatives
coincide modulo the diagonal
only if their coordinate tuples coincide literally, since a diagonal
difference would change their common coordinate sum by a multiple of \(d\).
This is the collision test in the recursion.

Canonically relabel edge directions in a rooted self-avoiding path by order
of first occurrence. If \(r\) labels have already appeared, a new label has
multiplicity \(d-r\). For a path state \(Q\), let \(w(Q,R)\) count the edge labels
that lead to the same canonical child state \(R\). The forward
self-avoiding-walk subtree has formal Green function

\[
H_Q(x)=\frac1{1-x\sum_{R\text{ child of }Q}w(Q,R)H_R(x)}.
\]

The coefficient of \(x^j\) at the empty path is \(\mu_{2j}\). Through \(j=16\) the
recursion visited \(294779635\) canonical states; at \(d=3\) it reproduces the
published honeycomb moments through order \(48\) \cite{r7}.

\subsection{The fixed-activity rational certificate}\label{the-fixed-activity-rational-certificate}

Let

\[
P_L(t)=\frac12\int\log(1+tx^2)\,d\rho_L(x)
\]

be pressure per vertex. Since \(x^2=y\in[0,20]\) for \(L=\Gamma_6\), put
\(z=y/10-1\in[-1,1]\). For rational \(t>0\), write

\[
\begin{aligned}
1+ty&=a+bz,\qquad a=1+10t,\qquad b=10t,\\
s&=\sqrt{1+20t},\qquad r=\frac{a-s}{b},\qquad C=\frac{a+s}{2}.
\end{aligned}
\]

Uniformly for \(z\in[-1,1]\),

\[
\log(a+bz)=\log C
+2\sum_{k\ge1}\frac{(-1)^{k+1}r^k}{k}T_k(z).
\]

Truncation after \(N\) terms, where \(N\ge0\) is an integer, has uniform error at most
\(2r^{N+1}/((N+1)(1-r))\).

The integrals of \(T_k(z)\) for \(k\le16\) are exact rational combinations of the
moments above. Square roots are enclosed by dyadic rationals and logarithms
by the identity

\[
\log x=2\operatorname{artanh}\frac{x-1}{x+1}
\]

after exact range reduction. Every series remainder is bounded by a rational
geometric tail.

At \(t=29/50\) and \(N=16\), outward rational decimal enclosures give

\[
0.609450453043169353759817
<P_{\Gamma_6}(t)<
0.609464645905759970546275.
\]

For the \(6\)-regular tree \(\mathbb T_6\), the matching density is the smaller
solution of

\[
t(1-p)^2=\frac p6\left(1-\frac p6\right),
\]

and its pressure is

\[
P_{\mathbb T_6}(t)
=\mathbb G_6(p)+\frac p2\log t.
\]

The same rational interval arithmetic gives

\[
0.609436394248973464942208
<P_{\mathbb T_6}(29/50)<
0.609436394248973464942209,
\]

and certifies exactly that

\[
\boxed{
P_{\Gamma_6}(29/50)-P_{\mathbb T_6}(29/50)
>\frac7{500000}.
}
\]

To convert pressure to perfect-matching entropy, let
\(g_L(p)=\lambda_L(p)-\mathbb G_6(p)\). Csikv\'ari proved that \(g_G\) is
nondecreasing for every finite vertex-transitive \(6\)-regular bipartite graph
\(G\) \cite{r8}. This passes to \(\Gamma_6\): along the radix quotients
\(G_q\to\Gamma_6\), finite-activity continuity gives
\(g_{G_q}(p)\to g_{\Gamma_6}(p)\) for every \(p<1\), so the pointwise limit is
nondecreasing on \([0,1)\). Since \(\lambda_{\Gamma_6}(1)\) is defined as the
limit as \(p\uparrow1\) and \(\mathbb G_6\) is continuous there, this extends the
monotonicity to \(p=1\).

The pressure comparison converts the certificate into a lower bound on
\(g_{\Gamma_6}(1)\). Put \(p=p_{\Gamma_6}(t)\). The attained infimum in
Section 2.1 gives \(\lambda_{\Gamma_6}(p)=P_{\Gamma_6}(t)-(p/2)\log t\).
Also \(\lambda_{\mathbb T_6}(p)=\mathbb G_6(p)\) \cite[Theorem 2.15]{r9}, while
the infimum definition gives

\[
P_{\mathbb T_6}(t)
\ge\mathbb G_6(p)+\frac p2\log t.
\]

Subtracting these relations gives

\[
g_{\Gamma_6}(p_{\Gamma_6}(t))
\ge P_{\Gamma_6}(t)-P_{\mathbb T_6}(t).
\]

Therefore

\[
\lambda_{\Gamma_6}(1)
\ge\mathbb G_6(1)+\frac7{500000}.
\]

Since \(e^{2\mathbb G_6(1)}=3125/1296\), Theorem 1.1 gives

\[
h_6\ge\frac{3125}{1296}e^{7/250000}
=2.41133294847608906899\ldots .
\]

This proves the lower half of Theorem 1.2.

\section{Convergent certified evaluation of the sharp base}\label{convergent-certified-evaluation-of-h_6}

The logarithm in
\(\lambda_{\Gamma_6}(1)=\int\log|x|\,d\rho_{\Gamma_6}(x)\) is singular at
zero. The missing endpoint control is supplied by Csikv\'ari's root estimate
\cite{r8} and its radix-limit extension justified in Section 4:

\[
\rho_{\Gamma_d}([-\varepsilon,\varepsilon])
\le\frac{2\sqrt{d-1}}d\varepsilon.
\]

For \(d=6\),

\[
\rho_{\Gamma_6}([-\varepsilon,\varepsilon])
\le\frac{\sqrt5}{3}\varepsilon
<\frac34\varepsilon.
\]

Let

\[
f_\varepsilon(x)=\log\max\{|x|,\varepsilon\}.
\]

Integration by parts gives

\[
0\le\int f_\varepsilon\,d\rho_{\Gamma_6}
-\lambda_{\Gamma_6}(1)
\le\frac34\varepsilon.
\]

Suppose an even polynomial \(Q\) satisfies the exactly certified uniform bound

\[
\|Q-f_\varepsilon\|_{\infty,[-2\sqrt5,2\sqrt5]}
\le\delta.
\]

Writing \(I(Q)=\int Q\,d\rho_{\Gamma_6}\), which is exactly computable from
finitely many moments, we obtain

\[
\boxed{
I(Q)-\delta-\frac34\varepsilon
\le\lambda_{\Gamma_6}(1)
\le I(Q)+\delta.
}
\]

Here the approximation can be made explicit. On \([-5,5]\), which contains the
root support, \(f_\varepsilon\) is \(1/\varepsilon\)-Lipschitz. Rescale this
interval to \([0,1]\). Its degree-\(K\) Bernstein polynomial has uniform error
at most \(5/(\varepsilon\sqrt K)\) by the binomial variance bound. Enclose the
finitely many logarithmic node values by rational intervals, choose their
precision and \(K\) so the total error is at most \(\delta\), and symmetrize the
resulting rational polynomial. Taking rational \(\varepsilon,\delta\to0\)
proves that exact moments produce a convergent sequence of rational two-sided
bounds on \(\lambda_{\Gamma_6}(1)\) and hence on \(h_6\).

\section{Exact finite circulants}\label{exact-finite-circulants}

\subsection{Complete affine census for orders 23--31}\label{complete-affine-census-for-23le-nle31}

Supports related by

\[
S\longmapsto uS+c,
\qquad u\in\mathbb Z_n^\times,\quad c\in\mathbb Z_n,
\]

give permutation-equivalent matrices. We enumerated all \(8148\) affine
classes of six-subsets for \(23\le n\le31\). The following class is the unique
minimizing affine class at each order.

\begin{table}[t]
\centering
\caption{Unique minimizing affine classes of six-element supports, orders 23 through 31.}
\label{tab:census}
\small
\setlength{\tabcolsep}{4pt}
\begin{tabular}{r r l r r}
\hline
$n$ & affine classes & minimizing support & exact permanent & $n$th-root rate \\
\hline
23 & 207 & $\{0,1,2,4,7,15\}$ & 3843409486 & 2.610518715946044918 \\
24 & 870 & $\{0,1,3,5,13,18\}$ & 9368913864 & 2.603077221944179924 \\
25 & 366 & $\{0,1,2,4,12,20\}$ & 22785392966 & 2.596009401396219872 \\
26 & 767 & $\{0,1,2,6,10,13\}$ & 55339674228 & 2.589367634679046236 \\
27 & 634 & $\{0,1,2,6,9,16\}$ & 134510172390 & 2.583307565903801233 \\
28 & 1252 & $\{0,1,4,15,20,22\}$ & 326803223040 & 2.577653350057210309 \\
29 & 598 & $\{0,1,2,5,14,23\}$ & 810203756246 & 2.574193451167119615 \\
30 & 2643 & $\{0,1,2,5,14,24\}$ & 1934592438260 & 2.567751448390291055 \\
31 & 811 & $\{0,1,3,8,12,18\}$ & 4598378639550 & 2.561362932953538240 \\
\hline
\end{tabular}
\end{table}

The nine displayed rates are strictly decreasing; this was checked exactly by
cross-power comparisons. The order-\(31\) support is a cyclic \((31,6,1)\)
difference set: its \(30\) ordered nonzero differences exhaust
\(\mathbb Z_{31}\setminus\{0\}\). Its translates are the lines of the cyclic
projective plane of order \(5\), and the associated bipartite graph is its
incidence graph.

\subsection{The order-35 upper certificate}\label{the-order-35-upper-certificate}

There are three Sidon affine classes at order \(35\). Their exact permanents
are:

\begin{center}
\small
\begin{tabular}{l r r}
\hline
canonical support & exact permanent & $35$th-root rate \\
\hline
$\{0,1,3,7,16,24\}$ & 163812873663198 & 2.547558874426894768 \\
$\{0,1,3,7,12,22\}$ & 164058070108318 & 2.547667744065163230 \\
$\{0,1,3,7,12,20\}$ & 164070859106478 & 2.547673418168322034 \\
\hline
\end{tabular}
\end{center}

This is a complete Sidon-class scan, not a complete scan of all \(1998\) affine
classes at order \(35\). For the upper bound on \(h_6\), only the first exact
evaluation is needed: \(h_6\le163812873663198^{1/35}\).

Together with Section 5.3, this completes Theorem 1.2.

The finite computations used two separately implemented exact permanent
engines. The primary engine applies Glynn's signed formula \cite{r11} with Gray-code updates of
the six affected factors; the verifier uses Ryser's all-subsets formula \cite{r12}.
Both use integer arithmetic, and their absolute-sum bounds fit in signed
\(128\)-bit accumulators throughout the certified range. Fresh affine
enumeration, support-set comparison, exact cross-powers, and direct cycle
checks on reference cases were included in the checks of Section 9. The
independent review of v4 recomputed all \(8148\) census permanents with a
separately written Ryser engine on independently enumerated affine classes;
every value agrees with the primary Glynn census, and each order has the
unique minimizing affine class shown above. It also recomputed all three
order-\(35\) Sidon permanents.

\section{What the result settles}\label{what-the-result-settles}

The unrestricted degree-six exponential bases were already known. Problem
10's corrected full chain is impossible in both the unrestricted and
circulant scopes because its upper target is too small. Its sole surviving
component was to improve the lower base for circulants. Theorem 1.1 goes
further: it identifies the best possible circulant base, proves that every
finite circulant has root rate at least it, and supplies an explicit connected
cyclic family approaching it. Theorem 1.2 gives an explicit strict numerical
improvement, while Section 6 proves that the entropy description admits
arbitrarily sharp exact rational evaluation in principle.

Several finer questions remain.

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  Obtain a high-precision numerical value, or a closed form, for \(h_6\).
\item
  Determine whether every nontrivial finite quotient satisfies a strict
  inequality above \(h_6\).
\item
  Characterize near-minimizing sequences. The natural expectation is that
  every bounded-length lattice vector must disappear, equivalently that the graphs must
  converge locally to \(\Gamma_6\).
\item
  Sharpen the quantitative modulus using lattice-specific information or a
  quantitative defect in the \(2\)-lift inequality.
\end{enumerate}

These do not affect the sharp exponential constant itself.

\section{Reproducibility statement}\label{reproducibility-statement}

The structural proofs are independent of computation. The computer-assisted
part consists of exact finite recursions and rational interval certificates.
The self-contained file
\emph{supplement-v7.tar.gz}, distributed as ancillary material with this
article, contains the source and data needed for the calculations. Its
README gives exact run commands and a SHA-256 manifest.

The package includes the primary Python moment recursion and rational
Chebyshev certifier, their stored order-\(32\) output, a separately written C++
moment implementation and its fresh output, the Glynn and Ryser permanent
engines, all \(8148\) raw affine-census records for orders \(23\) through \(31\),
and all three order-\(35\) Sidon records. It also includes the independent
review's separately written moment, rational-certificate, affine-enumeration,
and permanent programs, together with its complete census rerun records. A
quick standard-library check
reconstructs the rational pressure interval from stored moments, verifies
\(P_{\Gamma_6}(29/50)-P_{\mathbb T_6}(29/50)>7/500000\), checks affine
support coverage and minima, and compares all \(8148\) original permanent
values with the independent rerun after affine canonicalization.

The original Python \emph{verify\_certificate.py} is a fresh rerun using the same
moment and arithmetic modules as the primary driver; it is not a separate
implementation. The C++ moment source is separate from the Python moment
recursion. The separate v4 review independently reimplemented the rational
arithmetic and reran the full census with its own Ryser engine; its raw values
and comparison report are in the supplement. The order-\(35\) upper-certificate
permanent was also independently recomputed. All certificate decisions use
exact integers or rational intervals, while displayed decimals are only for
presentation.

\section*{Acknowledgments}

The author acknowledges substantial assistance from OpenAI Codex GPT-5.6 Sol
and Astra and Anthropic Claude Fable 5 and Fable 5.1 in developing and
checking the arguments, exact computations, and manuscript. Responsibility
for the final text rests with the author.

\end{document}